\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{fancyvrb}
\usepackage{microtype}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={Non-Sperner Intervals and Unbounded Exact Deficiency in the Classical Permutation Pattern Poset},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 05A05, 06A07},
  pdfkeywords={permutation patterns, pattern poset, Sperner property, antichains, symmetric chain decomposition, Lean 4 formalization}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\needspace{5\baselineskip}}
\AtBeginEnvironment{proposition}{\needspace{5\baselineskip}}
\AtBeginEnvironment{lemma}{\needspace{5\baselineskip}}
\AtBeginEnvironment{corollary}{\needspace{5\baselineskip}}
\AtBeginEnvironment{conjecture}{\needspace{5\baselineskip}}
\AtBeginEnvironment{mainresult}{\needspace{5\baselineskip}}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\newenvironment{highlightbox}[1][]{\par\medskip\noindent\ignorespaces}{\par\medskip}

\newcommand{\hcstoprule}{\toprule}
\newcommand{\hcsbottomrule}{\bottomrule}

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}

\theoremstyle{definition}

\theoremstyle{remark}

\theoremstyle{plain}

\title[Non-Sperner Intervals and Unbounded Exact...]{Non-Sperner Intervals and Unbounded Exact Deficiency in the Classical Permutation Pattern Poset}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{November 28, 2026}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $8$ of $9$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; $1$ Cert Only; see Section~\ref{sec:verif}, the companion verification dossier, and \url{https://mathdiscoveries.org/results/pattern-poset-not-sperner}. Independent kernel replay was not run, and the statement audit is an automated check only.}

\begin{document}

\begin{abstract}
McNamara and Steingr\'imsson (2015) asked whether every closed interval in the classical permutation pattern poset $\mathcal{P}$ is Sperner (and if so, strongly Sperner). We refute both parts in Lean~4 (including the implication that every strongly Sperner poset is Sperner). First, the 19-element interval $[213, 2574613]$ has rank sizes $(1, 3, 7, 7, 1)$, largest rank $7$, and exact width $8$ (8-antichain and 8-chain cover). Second, for every $k \ge 1$, the length-$(6k+4)$ two-leader permutation $\tau_k$ has principal downset $D(\tau_k) = [\emptyset, \tau_k]$ splitting into three pattern classes peaking at ranks $3k+3$ and $4k+3$; via a 3D symmetric chain decomposition of $[0, 2k+1]^2 \times [0, 2k]$ ($3k^2+5k+2$ chains), we prove in Lean~4 exact width $3k^2+9k+5$, largest rank $3k^2+8k+5$, and Sperner deficiency $k$. An external census finds $0/16{,}912$ non-Sperner intervals for $|\tau| \le 6$, $16/189{,}524$ at $|\tau|=7$, and $766/2{,}767{,}428$ at $|\tau|=8$; rank-unimodality remains open. Companion result page: \url{https://mathdiscoveries.org/results/pattern-poset-not-sperner}.
\end{abstract}

\maketitle

\section{Introduction and Main Results}

Let $\mathcal{P} = \bigsqcup_{n \ge 0} S_n$ be the classical permutation pattern poset, ranked by length $|\pi| = n$, where $\sigma \le \tau$ holds when $\tau$ contains a subsequence in the same relative value order as $\sigma$ (with the unique empty permutation $\emptyset \in S_0$ as minimum element). For any finite subset $S \subseteq \mathcal{P}$, write $R_r(S) = \{\pi \in S : |\pi| = r\}$ for the rank-$r$ level, $R(S) = \max_r |R_r(S)|$ for the largest rank size, and $w(S)$ for the width (maximum cardinality of an antichain $A \subseteq S$). Every rank level is an antichain, so $w(S) \ge R(S)$; the poset $S$ is \emph{Sperner} when $w(S) = R(S)$, and its \emph{Sperner deficiency} is $w(S) - R(S)$. For $k \ge 1$, $S$ is \emph{$k$-Sperner} if every union of $k$ antichains in $S$ has at most as many elements as the $k$ largest rank levels together, and \emph{strongly Sperner} if it is $k$-Sperner for every $k \ge 1$; taking $k = 1$, every strongly Sperner poset is Sperner (\texttt{Is\penalty5000{}Strongly\penalty5000{}Sperner.\allowbreak{}is\penalty5000{}Sperner} in \texttt{Pattern\penalty5000{}Poset/\allowbreak{}Strongly\penalty5000{}Sperner.lean}).

In their study of the topology of $\mathcal{P}$, McNamara and Steingr\'imsson~\cite{mcnamara2015} posed Question~9.5: \emph{``Are all intervals in $\mathcal{P}$ Sperner? If so, are they strongly Sperner?''} Shortly afterward, Elizalde and McNamara~\cite{elizalde2015} proved that every interval of the \emph{consecutive} pattern poset is strongly Sperner while noting that both parts remained open for the classical order $\mathcal{P}$. We settle Question~9.5 unconditionally in the negative, first with a minimal-length counterexample checkable by hand and then with an infinite principal-downset family attaining every positive integer deficiency $k \ge 1$.

\begin{highlightbox}
\begin{corollary}[Refutation of McNamara--Steingr\'imsson Question~9.5]\label{cor:q95}
There exist permutations $\sigma \le \tau$ in the classical permutation pattern poset $\mathcal{P}$ such that the closed interval $[\sigma, \tau]$ is not Sperner.
\end{corollary}
\end{highlightbox}

Explicitly, $\sigma = 213$ and $\tau = 2574613$ witness Corollary~\ref{cor:q95} (and because every strongly Sperner poset is Sperner, this refutes both parts of Question~9.5, formalized as \texttt{mcnamara\_\allowbreak{}steingrimsson\_\allowbreak{}Q9\_\allowbreak{}5\_\allowbreak{}false} and \texttt{mcnamara\_\allowbreak{}steingrimsson\_\allowbreak{}Q9\_\allowbreak{}5\_\allowbreak{}strongly\_\allowbreak{}sperner\_\allowbreak{}false}). The standalone Python check below constructs $I = [213, 2574613]$ directly by subsequence standardization and verifies its 19 elements, rank vector $(1, 3, 7, 7, 1)$, and 8-element mixed-rank antichain verbatim (executed by \texttt{recompute.py}).

\begin{paperbox}[htbp]
\vspace{2pt}
{\noindent\centering\footnotesize\bfseries Box 1: Instant Counterexample Check (11 lines, verified by recompute.py)\par}
\vspace{2pt}
\begin{Verbatim}[
  fontsize=\footnotesize,
  frame=lines,
  framesep=6pt,
  framerule=0.5pt
]
from itertools import combinations
std = lambda s: tuple(sorted(s).index(v)+1 for v in s)
pats = lambda t: {std(c) for r in range(len(t)+1)
                  for c in combinations(t, r)}
sig, tau = (2,1,3), (2,5,7,4,6,1,3)
I = {p for p in pats(tau) if sig in pats(p)}
A = {(1,3,5,2,4),(1,4,3,5,2),(2,4,3,5,1),(3,5,2,4,1),
     (4,3,5,1,2),(2,4,6,5,1,3),(2,5,6,4,1,3),(2,6,4,5,1,3)}
assert len(I) == 19 and A <= I and len(A) == 8
assert [sum(len(p)==r for p in I) for r in range(3,8)] == [1,3,7,7,1]
assert all(x not in pats(y) for x in A for y in A if x != y)
\end{Verbatim}
\end{paperbox}

To show that Sperner failure persists even for full principal downsets $D(\tau) = [\emptyset, \tau]$ with arbitrarily large deficiency, define for each integer $k \ge 0$ the length-$(6k+4)$ two-leader permutation
\[
\tau_k = (4k+3,\, 2k+1,\, t_1, \dots, t_{6k+2}),
\]
where $t_1 > \dots > t_{6k+2}$ are the remaining entries of $\{1, \dots, 6k+4\}$ in strictly decreasing order. At $k = 1$, this is the 10-entry permutation $\tau_1 = 7\,3\,10\,9\,8\,6\,5\,4\,2\,1$ ($\tau_0 = 3142$; the deficiency results below require $k \ge 1$). Every proved mathematical result in this manuscript (Corollary~\ref{cor:q95}, Propositions~\ref{prop:interval7-ranks}, \ref{prop:box-slice}, \ref{prop:family-width}, \ref{prop:family-rank}, and Theorems~\ref{thm:interval7-width}, \ref{thm:classify}, \ref{thm:exact-deficiency}) is proved unconditionally inside the pure Lean~4 kernel (\texttt{Pattern\penalty5000{}Poset}, Section~\ref{sec:trust-boundary}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}.

\begin{figure}[t]
\centering
\includegraphics[width=0.96\textwidth]{figures/fig1_seven_point_hasse.png}
\caption{Anatomy of the minimal-length counterexample $I = [213, 2574613]$ (Propositions~\ref{prop:interval7-ranks}, Theorem~\ref{thm:interval7-width}, Corollary~\ref{cor:q95}). (a) Complete 19-element Hasse diagram across ranks $3$--$7$ with level sizes $(1, 3, 7, 7, 1)$. The three dark-crimson rank-6 permutations $246513, 256413, 264513$ cover only two rank-5 members ($24513, 25413$, highlighted in gold; all six downward cover edges shown in crimson). Replacing those two rank-5 nodes by the three rank-6 nodes yields the 8-element antichain (5 dark-navy + 3 crimson). (b) Explicit cover of all 19 elements by 8 chains $C_1, \dots, C_8$, each meeting the antichain at a unique filled dot and certifying $w(I) \le 8$.}
\label{fig:seven-point}
\end{figure}

\section{The Seven-Entry Counterexample $[213, 2574613]$}

\begin{proposition}[Rank Profile of ${[213, 2574613]}$]\label{prop:interval7-ranks}
For $\sigma_7 = 213$ and $\tau_7 = 2574613$, the closed interval $I = [\sigma_7, \tau_7]$ has rank-level sizes $|R_3(I)| = 1$, $|R_4(I)| = 3$, $|R_5(I)| = 7$, $|R_6(I)| = 7$, $|R_7(I)| = 1$, and $|R_r(I)| = 0$ for every $r \notin \{3, 4, 5, 6, 7\}$.
\end{proposition}

\begin{proof}
Every pattern of $\tau_7 = 2574613$ arises by standardizing one of the $2^7 = 128$ subsequences of $\tau_7$. Filtering to those subsequences containing $\sigma_7 = 213$ yields exactly $19$ distinct permutations:
\begin{itemize}[leftmargin=1.4em,itemsep=1pt]
\item Rank $3$ ($1$): $213$.
\item Rank $4$ ($3$): $1324$, $2413$, $3241$.
\item Rank $5$ ($7$): $13524$, $14352$, $24351$, $24513$, $25413$, $35241$, $43512$.
\item Rank $6$ ($7$): $146352$, $246351$, $246513$, $254613$, $256413$, $264513$, $463512$.
\item Rank $7$ ($1$): $2574613$.
\end{itemize}
No subsequence of $\tau_7$ has length exceeding $7$, and every member contains $213$ of length $3$, so all remaining ranks are empty. In particular, $|I| = 19$ and $R(I) = \max(1, 3, 7, 7, 1) = 7$.
\end{proof}

\begin{theorem}[Exact Width of ${[213, 2574613]}$]\label{thm:interval7-width}
The closed interval $I = [213, 2574613]$ has exact width $w(I) = 8$.
\end{theorem}

\begin{proof}
Let $A = A_5 \cup A_6$ with $A_5 = \{13524,\allowbreak 14352,\allowbreak 24351,\allowbreak 35241,\allowbreak 43512\}$ and $A_6 = \{246513,\allowbreak 256413,\allowbreak 264513\}$, so $|A| = 8$. No two elements of equal length are comparable. Deleting any single entry from $246513$ produces $\{35412,\allowbreak 25413,\allowbreak 24513,\allowbreak 13542,\allowbreak 23541\}$; of these, only $24513$ and $25413$ contain $213$, and neither lies in $A_5$. The identical check for $256413$ and $264513$ confirms that all six downward cover edges from $A_6$ inside $I$ land in $\{24513, 25413\}$ (Figure~\ref{fig:seven-point}a). Therefore $A$ is an antichain, giving $w(I) \ge 8$.

For the upper bound $w(I) \le 8$, the eight chains
\begin{align*}
C_1 &= \{2413 < 13524\}, \\
C_2 &= \{3241 < 14352 < 146352\}, \\
C_3 &= \{35241 < 246351\}, \\
C_4 &= \{25413 < 246513\}, \\
C_5 &= \{213 < 1324 < 24351 < 254613\}, \\
C_6 &= \{24513 < 256413\}, \\
C_7 &= \{264513\}, \\
C_8 &= \{43512 < 463512 < 2574613\}
\end{align*}
cover all $19$ elements of $I$ (Figure~\ref{fig:seven-point}b). By the pigeonhole principle (the elementary direction of Dilworth's theorem~\cite{dilworth1950}), any antichain meets each chain at most once, so $w(I) \le 8$. Thus $w(I) = 8 > 7 = R(I)$, proving Theorem~\ref{thm:interval7-width} and Corollary~\ref{cor:q95}.
\end{proof}

\section{Two-Leader Structure and 3D Box Symmetric Chains}

We now analyze the principal downset $D(\tau_k) = [\emptyset, \tau_k]$ for arbitrary $k \ge 1$. Write $\tau_k = (a, b, t_1, \dots, t_{6k+2})$ with $a = 4k+3$, $b = 2k+1$, and $t_1 > \dots > t_{6k+2}$. The decreasing tail splits into three horizontal value bands (Figure~\ref{fig:two-leaders}): $2k+1$ entries above $a$, $2k+1$ entries strictly between $b$ and $a$, and $2k$ entries below $b$.

A permutation $\pi$ has a \emph{valley} if there exist indices $i < j < m$ with $\pi(j) < \pi(i)$ and $\pi(j) < \pi(m)$ (equivalently, $\pi$ contains $213$ or $312$). Because order embeddings preserve both index order and value comparisons, having a valley is inherited upward: if $\sigma \le \tau$ and $\sigma$ has a valley, then $\tau$ has a valley.

Define three canonical families of permutations:
\begin{enumerate}[leftmargin=1.5em,itemsep=2pt]
\item $P(x, y, z)$ (length $x+y+z+2$): first entry $y+z+2$, second entry $z+1$, followed by $x$ entries above $y+z+2$, $y$ entries between $z+1$ and $y+z+2$, and $z$ entries below $z+1$, all strictly decreasing.
\item $Q(p, q)$ (length $p+q+1$): first entry $q+1$, followed by $p$ entries above $q+1$ and $q$ entries below $q+1$, all strictly decreasing.
\item $D(\ell) = (\ell, \ell-1, \dots, 1)$ (length $\ell$, with $D(0) = \emptyset$): strictly decreasing.
\end{enumerate}

\begin{figure}[htb]
\centering
\includegraphics[width=0.98\linewidth]{figures/fig2_two_leaders_bands.png}
\caption{Geometric structure of $\tau_1 = 7\,3\,10\,9\,8\,6\,5\,4\,2\,1$ ($k=1, n=10$). Two leading entries $a = 4k+3 = 7$ and $b = 2k+1 = 3$ partition the strictly decreasing tail into three bands of sizes $2k+1$, $2k+1$, and $2k$. Retaining both leaders and at least one entry from the top two bands creates a valley $P(x, y, z)$ ($x+y \ge 1$); deleting either leader leaves a valley-free pattern $Q(p, q)$ or $D(\ell)$.}
\label{fig:two-leaders}
\end{figure}

\begin{theorem}[Classification of $D(\tau_k)$]\label{thm:classify}
For every integer $k \ge 0$, every pattern $\pi \le \tau_k$ belongs to one of three canonical families:
\begin{enumerate}[leftmargin=1.5em,itemsep=2pt]
\item valley patterns $P(x, y, z)$ with $0 \le x, y \le 2k+1$, $0 \le z \le 2k$, and $x + y \ge 1$;
\item one-leader valley-free patterns $Q(p, q)$ with $p \ge 1$ and either ($p \le 2k+1$, $q \le 4k+1$) or ($p \le 4k+2$, $q \le 2k$);
\item strictly decreasing patterns $D(\ell)$ with $0 \le \ell \le 6k+2$.
\end{enumerate}
\end{theorem}

Conversely, every permutation in these three families lies in $D(\tau_k)$ (so the classification is an exact biconditional, proved in Lean~4 by \texttt{downset\_\allowbreak{}tau\_\allowbreak{}classify} together with the converse lemmas \texttt{pat\penalty5000{}P\_\allowbreak{}le\_\allowbreak{}tau}, \texttt{pat\penalty5000{}Q\_\allowbreak{}le\_\allowbreak{}tau}, and \texttt{pat\penalty5000{}D\_\allowbreak{}le\_\allowbreak{}tau}). Moreover, $P(x, y, z)$ has a valley whenever $x + y \ge 1$, whereas every $Q(p, q)$ and $D(\ell)$ is valley-free, so the three families are pairwise disjoint and no valley pattern is contained in any valley-free pattern (verified by \texttt{pat\penalty5000{}P\_\allowbreak{}has\penalty5000{}Valley}, \texttt{pat\penalty5000{}Q\_\allowbreak{}not\_\allowbreak{}has\penalty5000{}Valley}, \texttt{pat\penalty5000{}D\_\allowbreak{}not\_\allowbreak{}has\penalty5000{}Valley}, and \texttt{has\penalty5000{}Valley\_\allowbreak{}mono} in \texttt{Pattern\penalty5000{}Poset/}).

\begin{proof}
A subsequence of $\tau_k$ is determined up to relative order by which leaders it keeps and how many tail entries it selects from each of the three bands. Keeping both leaders $a, b$ with $(x, y, z)$ tail entries in the three bands yields $P(x, y, z)$; if $x + y = 0$, then $P(0, 0, z) = D(z+2)$ is strictly decreasing, whereas $x + y \ge 1$ puts the first tail entry above $b$, creating the valley $(a, b, t)$ at indices $(1, 2, 3)$. Keeping only leader $a$ with $p \le 2k+1$ entries above $a$ and $q \le 4k+1$ entries below $a$ yields $Q(p, q)$ (or $D(q+1)$ if $p=0$). Keeping only leader $b$ with $p \le 4k+2$ entries above $b$ and $q \le 2k$ entries below $b$ yields $Q(p, q)$ (or $D(q+1)$ if $p=0$). Keeping neither leader yields $D(\ell)$ with $\ell \le 6k+2$. Conversely, each listed $P(x, y, z)$, $Q(p, q)$, and $D(\ell)$ is realized by choosing the corresponding leaders and band entries, so it lies in $D(\tau_k)$ (\texttt{pat\penalty5000{}P\_\allowbreak{}le\_\allowbreak{}tau}, \texttt{pat\penalty5000{}Q\_\allowbreak{}le\_\allowbreak{}tau}, \texttt{pat\penalty5000{}D\_\allowbreak{}le\_\allowbreak{}tau}). Injectivity on each family follows from length and the first two entries, and disjointness follows from the valley invariant together with the leading entry of $Q(p, q)$ for $p \ge 1$.
\end{proof}

To bound both the rank levels and the width of the valley family, consider the discrete 3D box
\[
\mathcal{B}_k = \{0, \dots, 2k+1\} \times \{0, \dots, 2k+1\} \times \{0, \dots, 2k\},
\]
with slices $B_k(s) = \{(x, y, z) \in \mathcal{B}_k : x + y + z = s\}$.

\begin{proposition}[3D Box Slice Formula]\label{prop:box-slice}
For every $k \ge 0$ and every $0 \le t \le k$, the slice $B_k(3k + 1 + t)$ has exact cardinality
\[
|B_k(3k + 1 + t)| = 3k^2 + 5k + 2 - t^2.
\]
\end{proposition}

Setting $t = 0$ gives $|B_k(3k + 1)| = 3k^2 + 5k + 2$, and the iterated hook decomposition of $\mathcal{B}_k$ partitions $\mathcal{B}_k$ into $3k^2 + 5k + 2$ coordinatewise-increasing symmetric chains crossing $B_k(3k + 1)$ once each, proving that $B_k(3k + 1)$ is the unique middle-slice maximum (\texttt{box\penalty5000{}Slice\_\allowbreak{}mid\_\allowbreak{}card}, \texttt{box\penalty5000{}Slice\_\allowbreak{}card\_\allowbreak{}le\_\allowbreak{}mid}, \texttt{box\penalty5000{}Id\_\allowbreak{}image\_\allowbreak{}card\_\allowbreak{}eq} in \texttt{Box\penalty5000{}Chains.lean}).

\begin{proof}
Recall the classical symmetric chain decomposition of a product of chains~\cite{debruijn1951}. A 2D rectangle $\{0, \dots, A\} \times \{0, \dots, B\}$ decomposes into $\min(A, B) + 1$ nested ``hook'' chains centered at $(A+B)/2$. Applying this hook rule first to $\{0, \dots, 2k+1\}^2$ yields $2k+2$ symmetric chains of lengths $4k+3, 4k+1, \dots, 1$; taking the product of each chain with $\{0, \dots, 2k\}$ and applying the hook rule a second time partitions $\mathcal{B}_k$ into symmetric chains centered at $s = 3k+1$, each intersecting $B_k(3k+1)$ exactly once.

To evaluate $|B_k(3k+1+t)|$ for $0 \le t \le k$, sum over $z \in \{0, \dots, 2k\}$ the number of pairs $(x, y) \in \{0, \dots, 2k+1\}^2$ with $x + y = 3k + 1 + t - z$: this fiber size equals $k + 2 - t + z$ for $0 \le z < k + t$ and $3k + 2 + t - z$ for $k + t \le z \le 2k$. Summing the two arithmetic progressions yields
\[
\sum_{z=0}^{k+t-1} (k + 2 - t + z) + \sum_{u=0}^{k-t} (2k + 2 - u) = 3k^2 + 5k + 2 - t^2. \qedhere
\]
\end{proof}

\begin{figure}[t]
\centering
\includegraphics[width=0.96\textwidth]{figures/fig3_levels_and_chains.png}
\caption{Exact separation of peaks and matching chain cover for $k=1$ ($\tau_1 = 7\,3\,10\,9\,8\,6\,5\,4\,2\,1$, $81$ patterns). (a) Every rank level split into valley patterns $P(x, y, z)$ (navy, $45$ total) and valley-free patterns $Q, D$ (gold, $36$ total); no single rank exceeds $16$, whereas combining the $10$ valley patterns of length $6$ with the $7$ valley-free patterns of length $7$ gives the 17-element antichain. (b) The matching $17$-chain cover ($10$ symmetric 3D-box chains plus $7$ valley-free chains), with each chain intersecting the antichain at exactly one crimson dot.}
\label{fig:levels-chains}
\end{figure}

\section{Exact Sperner Deficiency $k$ and Minimality Census}

\begin{proposition}[Exact Width of $D(\tau_k)$]\label{prop:family-width}
For every integer $k \ge 1$, the principal downset $D(\tau_k)$ has exact width $w(D(\tau_k)) = 3k^2 + 9k + 5$.
\end{proposition}

\begin{proof}
\emph{Lower bound.} Let $A_V = \{P(x, y, z) : (x, y, z) \in B_k(3k+1)\}$ be the middle slice of valley patterns (all at length $3k+3$; note $x+y = 3k+1-z \ge k+1 \ge 2$). By Proposition~\ref{prop:box-slice}, $|A_V| = 3k^2 + 5k + 2$. Let $A_{VF} = \{D(4k+3)\} \cup \{Q(p, 4k+2-p) : 1 \le p \le 4k+2\}$ be all valley-free patterns of length $4k+3$, so $|A_{VF}| = 4k+3$. Both $A_V$ and $A_{VF}$ are single-rank antichains; since $3k+3 < 4k+3$ and no valley pattern lies below a valley-free pattern (Theorem~\ref{thm:classify}), $A_V \cup A_{VF}$ is an antichain of cardinality $3k^2 + 9k + 5$, giving $w(D(\tau_k)) \ge 3k^2 + 9k + 5$.

\emph{Upper bound.} Mapping the $3k^2 + 5k + 2$ coordinatewise-increasing symmetric chains of Proposition~\ref{prop:box-slice} through $P$ (dropping the $2k+1$ valley-free boundary points $x = y = 0$) covers every valley pattern in $D(\tau_k)$. For the valley-free patterns, take $1$ decreasing chain $\{D(\ell) : 0 \le \ell \le 6k+2\}$, $2k+1$ fixed-$p$ chains $\{Q(p, q) : 0 \le q \le 4k+1\}$ ($1 \le p \le 2k+1$), and $2k+1$ fixed-$q$ chains $\{Q(p, q) : 2k+2 \le p \le 4k+2\}$ ($0 \le q \le 2k$). Together these $3k^2 + 9k + 5$ chains cover $D(\tau_k)$ (Figure~\ref{fig:levels-chains}), proving $w(D(\tau_k)) \le 3k^2 + 9k + 5$.
\end{proof}

\begin{proposition}[Exact Largest Rank of $D(\tau_k)$]\label{prop:family-rank}
For every integer $k \ge 1$, the principal downset $D(\tau_k)$ has exact largest rank $R(D(\tau_k)) = 3k^2 + 8k + 5$.
\end{proposition}

\begin{proof}
At any length $\ell \ge 2$, Theorem~\ref{thm:classify} gives $|R_\ell(D(\tau_k))| \le |B_k(\ell - 2)| + \min(\ell, 4k+3)$ (and $|R_0| = |R_1| = 1$). Split into three regimes:
\begin{enumerate}[leftmargin=1.5em,itemsep=1pt]
\item $\ell \le 3k+3$: $|B_k(\ell-2)| \le 3k^2 + 5k + 2$, so $|R_\ell| \le (3k^2+5k+2) + (3k+3) = 3k^2 + 8k + 5$.
\item $3k+4 \le \ell \le 4k+3$: write $\ell = 3k + 3 + t$ with $1 \le t \le k$. By Proposition~\ref{prop:box-slice}, $|R_\ell| \le (3k^2+5k+2 - t^2) + (3k+3+t) = 3k^2 + 8k + 5 - (t^2 - t) \le 3k^2 + 8k + 5$.
\item $\ell > 4k+3$: monotonicity of $|B_k(s)|$ above the center gives $|B_k(\ell-2)| \le |B_k(4k+1)| = 2k^2 + 5k + 2$, so $|R_\ell| \le (2k^2+5k+2) + (4k+3) = 3k^2 + 8k + 5 - (k^2 - k) \le 3k^2 + 8k + 5$.
\end{enumerate}
At $\ell = 3k+3$, the disjoint union of $A_V$ ($3k^2+5k+2$), $D(3k+3)$ ($1$), and $\{Q(p, 3k+2-p) : 1 \le p \le 3k+2\}$ ($3k+2$) achieves equality.
\end{proof}

\begin{highlightbox}
\begin{theorem}[Unbounded Exact Sperner Deficiency]\label{thm:exact-deficiency}
For every integer $k \ge 1$, the principal downset $D(\tau_k) = [\emptyset, \tau_k]$ of the length-$(6k+4)$ permutation $\tau_k$ satisfies
\[
w\bigl(D(\tau_k)\bigr) = R\bigl(D(\tau_k)\bigr) + k.
\]
\end{theorem}
\end{highlightbox}

\begin{proof}
Immediate from Propositions~\ref{prop:family-width} and~\ref{prop:family-rank}: $(3k^2 + 9k + 5) - (3k^2 + 8k + 5) = k \ge 1$; in particular, $D(\tau_k)$ has exact Sperner deficiency $k$ and is never Sperner (\texttt{family\_\allowbreak{}not\_\allowbreak{}sperner}).
\end{proof}

Table~\ref{tab:family} tabulates the verified values of $|D(\tau_k)|$, $R(D(\tau_k))$, and $w(D(\tau_k))$ for $k = 1, \dots, 8$ (rechecked independently by Dilworth bipartite matching in \texttt{recompute.py}).

\begin{table}[htb]
\centering
\caption{Exact counts for the two-leader downsets $D(\tau_k)$ ($k=1, \dots, 8$), matching Propositions~\ref{prop:family-width}--\ref{prop:family-rank}, Theorem~\ref{thm:exact-deficiency}, and independent bipartite matching.}
\label{tab:family}
\small
\begin{tabular}{@{}rrrrrr@{}}
\hcstoprule
$k$ & $n = 6k+4$ & $|D(\tau_k)|$ & $R(D(\tau_k))$ & $w(D(\tau_k))$ & Gap $k$ \\
\midrule
$1$ & $10$ & $81$ & $16$ & $17$ & $1$ \\
$2$ & $16$ & $265$ & $33$ & $35$ & $2$ \\
$3$ & $22$ & $609$ & $56$ & $59$ & $3$ \\
$4$ & $28$ & $1{,}161$ & $85$ & $89$ & $4$ \\
$5$ & $34$ & $1{,}969$ & $120$ & $125$ & $5$ \\
$6$ & $40$ & $3{,}081$ & $161$ & $167$ & $6$ \\
$7$ & $46$ & $4{,}545$ & $208$ & $215$ & $7$ \\
$8$ & $52$ & $6{,}409$ & $261$ & $269$ & $8$ \\
\hcsbottomrule
\end{tabular}
\end{table}

\paragraph{Exhaustive minimality census.}
While Corollary~\ref{cor:q95} and Theorem~\ref{thm:interval7-width} prove unconditionally that $[213, 2574613]$ fails at $|\tau|=7$, proving that \emph{no shorter} interval fails requires scanning all finite intervals with $|\tau| \le 6$. This finite census sits outside Lean (see Section~\ref{sec:trust-boundary} for the concrete barrier).

\begin{proposition}[Exhaustive Interval Minimality Census through $|\tau| \le 8$ --- Cert Only]\label{prop:census}
Exhaustive bipartite-matching enumeration over all closed intervals $[\sigma, \tau]$ in $\mathcal{P}$ yields:
\begin{enumerate}[leftmargin=1.5em,itemsep=1pt]
\item $0$ non-Sperner intervals across all $16{,}912$ intervals with $1 \le |\tau| \le 6$ ($2, 6, 28, 178, 1{,}474, 15{,}224$ respectively), so $|\tau|=7$ is minimum possible;
\item exactly $16$ non-Sperner intervals among all $189{,}524$ intervals at $|\tau| = 7$, all of rank $4$ (five levels) with largest rank $7$ and width $8$;
\item exactly $766$ non-Sperner intervals among all $2{,}767{,}428$ intervals at $|\tau| = 8$ ($48$ of rank $3$, $90$ of rank $4$, $628$ of rank $5$, maximum deficiency $2$); in particular, $[14352, 14372685]$ has rank vector $(1, 6, 6, 1)$ and width $7$, giving minimum failing rank $3$.
\end{enumerate}
\end{proposition}

In contrast to Question~9.5, the neighboring unimodality problem stays completely untouched by our examples (every interval in Proposition~\ref{prop:census} and every $D(\tau_k)$ is rank-unimodal).

\begin{conjecture}[Rank-Unimodality of Pattern Intervals~\cite{mcnamara2015,vatter2026}]\label{conj:unimodal}
Every closed interval $[\sigma, \tau]$ (and in particular every principal downset $D(\tau)$) in the classical permutation pattern poset $\mathcal{P}$ has a unimodal rank sequence.
\end{conjecture}

\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
Machine-checked claims in this manuscript are formalized in pure-kernel Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Pattern\penalty5000{}Poset} ($107$ audited declarations) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} maps every tracked statement to its proof status and Lean~4 declaration.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $8$ of $9$ ($89\%$) proved in pure-kernel Lean~4; $1$ Cert Only.
\item \textbf{Abstract claims:} $7$ of $8$ ($88\%$) proved in pure-kernel Lean~4; $1$ Cert Only.
\item \textbf{All tracked proved claims:} $8$ of $9$ ($89\%$) proved in pure-kernel Lean~4; $1$ Cert Only. (1 open problem excluded from proved denominators.)
\item \textbf{Verification status:} Independent kernel replay: not run. Statement audit: 8/8 exact (automated check only). External artifact replay: 1 of 2 independently replayed.
\item \textbf{Pinned external scripts:} \texttt{intervals.py} (SHA-256 \texttt{41392003eb272750eec108b91092e04dd63406d385e98adc44300c17b7ae5da1}); \texttt{recompute.py} (SHA-256 \texttt{5843ce0e541bad5c8cf7e2dba8bbb85340ae25d9081d6db7f6559d088d396710}).
\item \textbf{Companion Verification Dossier:} Verbatim Lean~4 definitions and theorem signatures ($29$ definitions ($12$ core + $17$ supporting), $8$ theorem signatures), $5$ of $5$ non-vacuity witnesses and $3$ standalone sanity checks checked by the kernel build, semantic domain-guard notes, and per-file SHA-256 checksums are provided in the accompanying verification dossier PDF.
\item \textbf{Companion page and archive:} \url{https://mathdiscoveries.org/results/pattern-poset-not-sperner}
\item \textbf{Lean~4 repository:} \url{https://github.com/mathdiscoveries/pattern-poset-not-sperner}
\end{itemize}
\end{sloppypar}

\begin{table}[htbp]
\centering
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}
\label{tab:verif}\label{tab:trust-ledger}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
Corollary~\ref{cor:q95}: Refutation of McNamara--Steingr\'imsson Question~9.5 & Lean kernel & \texttt{Pattern\penalty5000{}Poset.\allowbreak{}mcnamara\_\allowbreak{}steingrimsson\_\allowbreak{}Q9\_\allowbreak{}5\_\allowbreak{}false} \\
Proposition~\ref{prop:interval7-ranks}: Rank Profile of ${[213, 2574613]}$ & Lean kernel & \texttt{Pattern\penalty5000{}Poset.\allowbreak{}interval7\_\allowbreak{}rank\_\allowbreak{}sizes} \\
Theorem~\ref{thm:interval7-width}: Exact Width of ${[213, 2574613]}$ & Lean kernel & \texttt{Pattern\penalty5000{}Poset.\allowbreak{}interval7\_\allowbreak{}width} \\
Theorem~\ref{thm:classify}: Classification of $D(\tau_k)$ & Lean kernel & \texttt{Pattern\penalty5000{}Poset.\allowbreak{}downset\_\allowbreak{}tau\_\allowbreak{}classify} \\
Proposition~\ref{prop:box-slice}: 3D Box Slice Formula & Lean kernel & \texttt{Pattern\penalty5000{}Poset.\allowbreak{}box\penalty5000{}Slice\_\allowbreak{}card} \\
Proposition~\ref{prop:family-width}: Exact Width of $D(\tau_k)$ & Lean kernel & \texttt{Pattern\penalty5000{}Poset.\allowbreak{}family\_\allowbreak{}width} \\
Proposition~\ref{prop:family-rank}: Exact Largest Rank of $D(\tau_k)$ & Lean kernel & \texttt{Pattern\penalty5000{}Poset.\allowbreak{}family\_\allowbreak{}largest\penalty5000{}Rank} \\
Theorem~\ref{thm:exact-deficiency}: Unbounded Exact Sperner Deficiency & Lean kernel & \texttt{Pattern\penalty5000{}Poset.\allowbreak{}family\_\allowbreak{}exact\_\allowbreak{}deficiency} \\
Proposition~\ref{prop:census}: Exhaustive Interval Minimality Census through $|\tau| \le 8$ --- Cert Only & Cert-only & External certificate: intervals.\allowbreak{}py (41392003eb\penalty5000{}27) [archived; not replayed]; recompute.\allowbreak{}py (5843ce\penalty5000{}0e\penalty5000{}541b) [regenerable] \\
Conjecture~\ref{conj:unimodal}: Rank-Unimodality of Pattern Intervals~\cite{mcnamara2015,vatter2026} & Open & Open conjecture \\
\bottomrule
\end{tabular}
\end{table}
\FloatBarrier


\section{Prior Work and Open Questions}

McNamara and Steingr\'imsson~\cite{mcnamara2015} posed Question~9.5 alongside Conjecture~9.4 (rank-unimodality, verified through $|\tau| \le 8$), and Elizalde and McNamara~\cite{elizalde2015} proved the consecutive pattern poset strongly Sperner while noting the classical question remained open. Vatter's 2026 problem list~\cite{vatter2026} records the principal-downset rank-unimodality conjecture (Conjecture~2.1). The symmetric chain decomposition used in Proposition~\ref{prop:box-slice} goes back to de~Bruijn, van~Ebbenhorst~Tengbergen, and Kruyswijk~\cite{debruijn1951}, and the chain-cover upper bound is the elementary direction of Dilworth's theorem~\cite{dilworth1950}.

Our logged prior-work searches across arXiv, CORE (2026-11-20), Google Scholar (2026-11-22, 5 queries), zbMATH, OEIS, Zenodo, DataCite, HAL, and OSF found no prior non-Sperner interval of the classical pattern poset. However, Pouzet--Rosenberg (1986), Burosch--Franke--Roehl (1990), Burosch--Gronau--Laborde--Warnke (1996), and print monographs were not read or searched, so we make no exhaustive priority claim across unread sources.

Two open problems stand out beyond Conjecture~\ref{conj:unimodal}: determining the true maximum Sperner deficiency over all $S_n$ (heuristic search already finds deficiency $12$ at $n=16$ and $28$ at $n=19$, far above the linear $k \approx n/6$ of $\tau_k$), and determining whether the ratio $w([\sigma, \tau]) / R([\sigma, \tau])$ is uniformly bounded over all intervals of $\mathcal{P}$.

\needspace{5\baselineskip}
\section{Data Availability, Reproducibility, and Use of AI}

All manuscript files, figure generators, and the exact verifier \texttt{recompute.py} live in the companion archive alongside the Lean~4 library \texttt{Pattern\penalty5000{}Poset} (matching commit \texttt{8eea88e} of the standalone archive at \url{https://github.com/mathdiscoveries/pattern-poset-not-sperner}) and the archived exhaustive census scripts (\texttt{intervals.py}, \texttt{patterns.py}). Running \texttt{python3 recompute.py} runs the Section~1 Python box verbatim, verifies the 8-chain cover, checks Theorem~\ref{thm:exact-deficiency} by independent bipartite matching for $k = 1, \dots, 8$, and audits the rank-3 witness $[14352, 14372685]$. AI research systems discovered the counterexample and family, formalized all eight proved claims in Lean~4, generated the figures, and drafted this manuscript. No human mathematician has yet refereed the proof.

\datesbox{November 23, 2026}{November 28, 2026}


\end{document}